\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,left=26mm,right=26mm,top=21mm,bottom=20mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Prob}{\mathbb P}
\newcommand{\Bin}{\operatorname{Bin}}
\hypersetup{pdftitle={A conditional Lean reduction for two-class Bernoulli mean exceedance},pdfauthor={Robert Barritz}}
\begin{document}
\begin{center}
{\LARGE\bfseries A conditional Lean reduction for two-class Bernoulli mean exceedance\par}
\vspace{0.7em}
Robert Barritz\par
{\small\bfseries Prepared with substantive AI assistance\par}
\vspace{0.4em}
{\small Preprint \textperiodcentered\ Version 1 \textperiodcentered\ 15 November 2026\par}
\end{center}
\begin{abstract}
A mean-exceedance proof can change its weights and its Bernoulli bias along the way. We describe a Lean formalization that connects these changes through one minimizing witness and an event whose threshold stays fixed during the change of bias. For two weight classes, the reduction uses an active-row certificate for a finite maximum of affine functions. For the previously published candidate with eight equal exceptional weights, Lean reduces the real-weight inequalities to one explicit finite premise. An exact checker turns ordered endpoint certificates into instances of that premise. We explain how the checker establishes coverage and the strict probability inequality. Clean Lean replays and a joint audit cover the units at ordinary multiplicities 80 and 99, totaling 23,417 endpoints.
\end{abstract}
\noindent\textbf{Assurance status.}
The principal claims of this manuscript are provisional candidates. Lean checked the reduction conditional on its finite premise and verified the corresponding finite inequalities at the multiplicities listed below. The reduction and the two largest finite units ran in separate Lean replays. The original-weight result still requires the full finite premise. No qualified human mathematical examination of this manuscript is recorded.

\noindent\textbf{Reproducibility scope.}
The support supplies standalone sources and replay instructions for $n=80$ and $n=99$, and source and archived evidence for their joint audit. A joint replay driver is absent from the support. Reconstructing the exact conditional analytic proof requires a separately held private adaptation archive.

\section{The formalization problem}
Let the independent coordinates have common Bernoulli bias $\alpha$, and let their nonnegative weights sum to one. The mean of the weighted sum is $\alpha$. Milojevi\'c and Sudakov conjectured that the probability of meeting or exceeding the mean is at least $\alpha$ for $0\le\alpha\le 1/3$ \cite{ms}. The case study is the earlier written candidate proof for eight weights of one value and $n$ of another \cite{k8}. The weight classes can occur in either order.

The proof must identify which event gets transported when both weights and bias change. It must also show that the finite calculation covers every rational endpoint left by the analytic proof. The formalization uses the same minimizing witness in the endpoint classification and the event-containment proof. After lifting the selected event to the original winning event, it varies the probability bias with the latter event fixed. On the finite side, the proof checks coverage of the ordered keys independently of the arithmetic on those keys. Section~4 explains how the selector splits into analytic cases and retained keys. The companion verification report identifies the corresponding Lean declarations and evidence.

The propagation inequality comes from the classical Moore--Shannon reliability argument \cite{moore}. The selector is a one-variable affine optimization certificate. Dvorak and Kolmogorov formalize general linear programming duality in Lean \cite{dv}; our use needs the signs of specific active rows and an endpoint selection convention. Packed exact calculation and checker soundness have precedents, including Tomar's formalization of planar central configurations \cite{tomar}. Keller's conjecture provides a related example of formalizing the reduction to discrete instances and checking the resulting certificates \cite{keller}. The contribution here is the connection between the real-weight event, the rational endpoint, and the exact ordered census for this probability problem.

\section{Selecting a capacity and completing the losing family}
Write $m,n>0$ for the class sizes and $a,b\ge0$ for the original weights, with $ma+nb=1$. For a subset $S$ of coordinates, let $i(S),j(S)$ be its class counts. Form the family
\[
 \mathcal D=\{S:i(S)a+j(S)b\le\alpha\}.
\]
If some weight exceeds $\alpha$, success of that coordinate implies the desired bound directly. Otherwise all singletons are in $\mathcal D$. On the full weight simplex the capacity is the minimum of $\max_{S\in\mathcal D}w(S)$ over normalized nonnegative $w$. Membership in $\mathcal D$ depends only on the class counts, so class permutations preserve $\mathcal D$. Averaging over them does not increase the objective. Indeed, each permuted weight vector has the same maximum, and the average weight of each member of $\mathcal D$ is bounded by that common maximum. The full-simplex minimum can therefore be found among block weights. With $x$ the mass of the first class the objective is the maximum of rows
\[
 \ell_{ij}(x)=\frac{i}{m}x+\frac{j}{n}(1-x),
 \qquad 0\le x\le1,\qquad (i,j)\in\{(i(S),j(S)):S\in\mathcal D\}.
\]

\begin{lemma}
For a finite nonempty family of real affine rows, let $F$ be their maximum on $[0,1]$. If 0 minimizes $F$, choose 0. Otherwise if 1 minimizes $F$, choose 1. In the remaining case choose the leftmost minimizer $x_*$. At a chosen left endpoint some active slope is nonnegative, and at a chosen right endpoint some active slope is nonpositive. At an interior choice there are active slopes $u_-<0\le u_+$. Conversely, two active slopes $u_-<0\le u_+$ at an interior point certify that it minimizes $F$ and that $F(y)>F(x_*)$ for every $0\le y<x_*$.
\end{lemma}
\begin{proof}
Continuity gives a compact nonempty set of minimizers. At a point $x_*$, each inactive row has positive slack, so on a sufficiently short common interval its value stays below $F(x_*)$. If every active slope were negative, a short feasible step to the right would lower the maximum. If every active slope were positive, a short feasible step to the left would do the same. At a leftmost interior minimizer, all active slopes being nonnegative would make a short step to the left leave the maximum at most $F(x_*)$, also impossible. For the certificate's converse inequalities, the active row of negative slope lies strictly above $F(x_*)$ to its left, and the active row of nonnegative slope lies weakly above it to its right. The relevant one-sided comparison also proves the endpoint bounds.
\end{proof}

The nonnegative slope may be zero. For instance $\max\{(1-x)/2,1/4,x/2\}$ has its minimum at $1/2$ with a horizontal row, and $\max\{(1-x)/2,1/3,x/2\}$ has a whole interval of minimizers starting at $1/3$. The left edge of the latter interval is certified by the falling row and the constant row. For the count rows, an interior pair of active rows has different rational slopes, so their intersection and common height are rational. The boundary choices use the corresponding single-class rows.

Put $t=F(x_*)$ and write $w_*$ for the selected weight vector. Singletons give $t\ge 1/(m+n)$, and feasibility of the original weights gives $t\le\alpha$. Complete the selected losing family to $\mathcal C=\{S:w_*(S)\le t\}$. Every member of $\mathcal D$ is in $\mathcal C$. Since $\mathcal C$ contains $\mathcal D$, its full-simplex capacity is at least $t$, and testing $w_*$ gives a value at most $t$. In particular the same witness still minimizes after completion. Strict winners for the completed event are original strict winners. These facts keep the selected endpoint and the event comparison tied to the same witness.

\section{Propagating a fixed event}
For an increasing event $E$ on the finite Boolean cube let $h(p)=\Prob_p(E)$. With $E$ fixed, the following is the form used in Lean:
\[
 0<t\le\alpha<1,\quad h(t)\ge t
 \quad\Longrightarrow\quad h(\alpha)\ge\alpha .
\]
For the differential step, split the event on one coordinate. The false and true sections have probabilities $g$ and $f$ with $0\le g\le f\le1$, and $h=(1-p)g+pf$. Setting $G(z)=z(1-z)$ and $d=f-g$, one has
\[
 G(h)=(1-p)G(g)+pG(f)+p(1-p)d^2.
\]
Differentiation adds $d$ to the weighted section derivatives. Induction, starting at constant events in dimension zero, gives $p(1-p)h'\ge G(h)$ because $d\ge d^2$. For a nontrivial event, $0<h(p)<1$ at interior biases. The derivative of the odds ratio $h(p)(1-p)/(p(1-h(p)))$ has the sign of $p(1-p)h'-G(h)$. At $t$ the ratio is at least one, so it is at least one at $\alpha$. Constant events satisfy the implication directly.

In the application let $E=\mathcal D^{\,c}$, whose threshold is $\alpha$. The selected endpoint supplies $\Prob_t(\mathcal C^{\,c})\ge t$. Containment first gives $\Prob_t(E)\ge t$, then propagation gives $\Prob_\alpha(E)\ge\alpha$. A moving event such as $\{S:w(S)>p\}$ does not satisfy the fixed-event hypothesis used in this deduction.

\section{The finite premise and its certificates}
Write \texttt{RetainedBound} for the assertion that every retained endpoint at $1\le n\le99$ has strict completed-event probability above its selector bias.

\begin{theorem}[Conditional original-weight bound]
Assume \texttt{RetainedBound}. For $n\ge1$, $a,b\ge0$, and $8a+nb=1$, take independent $Y\sim\Bin(8,p)$ and $X\sim\Bin(n,p)$. Then
\[
 \Prob_p(aY+bX>p)\ge p\quad(0<p<1/3),\qquad
 \Prob_p(aY+bX\ge p)\ge p\quad(0\le p\le1/3).
\]
\end{theorem}
The corresponding Lean proofs of the reduction and the audited finite units were replayed separately. At $1/3$, choose a left neighborhood whose lower endpoint exceeds every possible sum strictly below $1/3$. Throughout that neighborhood the strict winning event agrees with the weak event at $1/3$. Its probability is a polynomial in the bias, so the lower bound passes to the endpoint by continuity.

The possible selected endpoints divide into the cases in Table~\ref{tab:endpoint-cases}. On the ordinary face all mass lies on the $n$ ordinary coordinates, so the event is $X>j$ at bias $j/n$. On the exceptional face it is $Y>j$ at $j/8$. In the interior the selected weights are proportional to positive coprime integers $A,B$. Let $s$ be the mass of a tight row in these integer units. Set $d=A/B$, $R=s/B$, and let $p=s/(8A+nB)=R/(n+8d)$ be the selected bias. The event is $X+dY>R$. The key constraints $r\ge1$, $A\le Br$ and $s=Br+kA$ give $R\ge\max(1,d)$, which is needed for the interior estimates.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.41\linewidth}p{.54\linewidth}@{}}
\toprule
Selected case & Source of the strict endpoint bound\\
\midrule
Ordinary face, $p=j/n$, $1\le j$, $3j<n$ & Exact ordinary-face certificates for $n\le99$. For $n\ge100$, use the large-$n$ argument with $d=0$, $R=j$.\\
Exceptional face, $p=j/8$, $j=1,2$ & Evaluate the two eight-trial binomial probabilities directly.\\
Interior, $n\ge100$ & Use the large-$n$ bounds below for $d<1$ and $d\ge1$.\\
Interior, $8\le n\le99$, $d\ge1$, $p\le1/8$ & The low-bias bound uses a restricted binomial quarter-tail estimate.\\
All other interior keys, $n\le99$ & The retained finite premise \texttt{RetainedBound}.\\
\bottomrule
\end{tabular}
\caption{How the selector cases supply the completed-event bound at the selected bias.}
\label{tab:endpoint-cases}
\end{table}

To see where the analytic bounds enter, condition on $Y=i$ and write $T_i=\Prob_p(X>R-id)$. If $d\ge1$ and $p\le1/8$, then $R-d=np+(8p-1)d\le np$ and the capacity conditions give $np\ge1/2$ when $n\ge8$. The Lean quarter-tail bound gives $T_1\ge1/4$. Combining this with the reflected pairs of ordinary tails and the exceptional binomial coefficients gives a strict surplus. This supplies the small-$n$ exclusion as well as the low-bias part of the large-$n$ proof. In the large-$n$ branch ($n\ge100$), the Gaussian bounds for $d\ge1$ and $p\ge1/8$ split at $1/4$. The proof combines the positive coefficients of the remaining tails with Gaussian lower bounds, subtracting the error weighted by those coefficients.

For $d<1$ in the large-$n$ branch, assume $n\ge100$ throughout. When $p<1/8$, all rows dominate the same ordinary tail. If $np\ge4$, then $R<\lfloor np\rfloor+2$, and reflection and adjacent binomial masses give $\Prob_p(X>\lfloor np\rfloor+1)\ge1/7>p$. If $np<4$, the first ordinary mass above $R$ suffices. For $d<1$ and $p\ge1/8$, each row instead uses a Gaussian estimate. For $n\ge100$ and $1/8\le p\le1/3$, the restricted Berry--Esseen input bounds the ordinary CDF at every real cut $s'$ by
\[
 \Prob_p(X\le s')\le \Phi\!\left(\frac{s'-np}{\sigma}\right)
 +\frac{293}{625}\frac{p^2+(1-p)^2}{\sigma},
 \qquad \sigma=\sqrt{np(1-p)} .
\]
Here $\Phi$ is the standard normal CDF. The exact error interface, the 203-cell coverage argument and the differences from the earlier written proof \cite{k8} are described in the verification report. The error bound uses a local adaptation of the pinned upstream Berry--Esseen proof \cite{be}.

An interior key $(A,B,s)$ gives positive integer weights $A,B$, total $M=8A+nB$, and bias $s/M$. Write $Q=M-s$. The numerator $N$ of strict winning probability over denominator $M^{n+8}$ and the scaled bias $T$ are
\[
 N=\sum_{\substack{0\le i\le8,\ 0\le j\le n\\Ai+Bj>s}}
 \binom 8i\binom nj s^{i+j}Q^{8+n-i-j},
 \qquad T=sM^{n+7}.
\]
Checking $T<N$ gives the strict probability statement. For completeness, an active row at exceptional count $i$ requires $s-iA$ to be a multiple of $B$ in $[0,Bn]$. Its slope sign compares $iM$ with $8s$. For active rows $(k,r)$ and $(i,j)$ of negative and nonnegative slope, respectively, $kM<8s\le iM$ and $(i-k)A=(r-j)B$. Thus $i>k$, $B$ divides $i-k$, and $r\ge r-j\ge A$. Also $3s<M$ implies $k<8/3$. These are the bounds behind the enumeration \cite[Lemma~3 and Proposition~6]{k8}. The reference enumeration uses coprime $A,B$ and a representation $s=Br+kA$ with $0\le k\le2$, $1\le B\le8-k$, $1\le A\le Bn$, $1\le r\le n$, $A\le Br$, $3s<M$, and $kM<8s$. It also checks for active rows of negative and nonnegative slope. The reference set admits a key when such a representation exists. It contains every selected interior key and may include other keys. Equality in $8s\le iM$ allows a horizontal active row. For $n\le99$, the retained set consists of reference keys after removing those with $n\ge8$, $B\le A$, and $8s\le M$.

For a fixed $i$, the inner sum is a binomial tail. With a radix $L>M^n+1$, the coefficient of $L^{n-j}$ in $(s+QL)^n$ is the ordinary binomial weight at $j$. For cutoff $c$, reducing modulo $L^{n+1-c}$ removes the terms with $j<c$. Taking the remainder modulo $L-1$ then adds the surviving coefficients, since $L\equiv1\pmod{L-1}$ and their sum is at most $M^n<L-1$. The two out-of-range cutoffs use the total mass and zero. For example, with $n=2$, $s=1$, $Q=2$ and $L=11$, the packed integer is $529$. At cutoff $c=1$ the two remainders give $529\bmod 121=45$ and $45\bmod 10=5$, the sum of the coefficients $1$ and $4$. Lean proves the extraction identity before applying it to the saved numerators.

The completeness check uses three facts. Every projected key belongs to the retained reference set. Strict order makes the projected keys distinct, including across chunk boundaries. Finally, the checker counts each key by its smallest active negative index. With an active negative row $(k,r)$, the preceding candidate at the same height is $(k-B,r+A)$, and its slope is also negative whenever it is feasible. Thus the owner test is $k<B$ or $r+A>n$ \cite[Lemma~7]{k8}. The count theorem identifies the resulting count with the size of the retained reference set. Since a subset of a finite set with the same size is the whole set, the projected keys exhaust the retained reference set. Both lists follow the same order, so they agree as lists. The declarations \nolinkurl{rawKeptCount_eq_retained_length} and \nolinkurl{keyChunkCertificate_sound} give the count and the list equality.

The arithmetic checker verifies the numerator $N$, the threshold $T$ and $T<N$ for each numerical record. The unit proof matches those records to the proved key list by projection. The theorem \nolinkurl{endpointUnitAccept_reference_probability} then finds the corresponding record for any retained reference key and gives its strict probability inequality. The $n=99$ combined import checks the unit theorem together with the count and key equality. The declaration audit follows their proof dependencies.

\begin{center}
\begin{tabular}{rrl}
\toprule
Ordinary multiplicity & Retained endpoints & Evidence in this edition\\
\midrule
2 & 15 & Earlier clean replay\\
16 & 414 & Earlier clean replay\\
64 & 5,995 & Earlier clean replay\\
80 & 9,283 & Clean replay and audit passed\\
99 & 14,134 & Clean replay and audit passed\\
\bottomrule
\end{tabular}
\end{center}
The original K8 census contains 480,600 retained endpoints. The five units in the table account for 29,841 of them. At $n=80$, the regenerated key and arithmetic streams match the respective frozen census digests. The $n=99$ audit contained all 3,961 expected theorem names. The archived joint Lean import checks the semantic conclusions and duplicate-free key proofs for both units. The 203-cell analytic backport and the ordinary-face calculation have separate replay records. The conclusion at the original weights still takes the full retained premise as an assumption.

\section{Assurance and supporting material}
The author uses the \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R), his own published research and verification protocol, version 2.6, editorial edition 2 \cite{aimr}. The proof dependencies use \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The evidence and replay scope are recorded in \nolinkurl{VERIFICATION.md} inside \nolinkurl{lean_methods_v1_support.zip}. The support provides the standalone finite sources and archived joint audit evidence. Reconstructing the exact conditional proof requires an adaptation archive held separately in the private research record.

Robert Barritz directed the investigation and retains responsibility for the manuscript. OpenAI Codex assisted with formalization, verification and writing, and ChatGPT (OpenAI) contributed finite certificates and replay evidence. Claude (Anthropic) and ChatGPT provided adversarial AI review of earlier drafts. The verification report records the scope of those reviews. Original material is offered under CC0 1.0. Third-party material retains its applicable rights. Corrections can be reported at \url{https://tally.so/r/XxVr7O} with the affected statement and edition.

\end{document}